\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\title{Reference-Aperture Limits for a Strictly Local Quantum Cellular Automaton Index}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\ \texttt{teller.lin@outlook.com}\\ \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{27 December 2026 (Revision 1: AI and citation clarification)}
\begin{document}
\maketitle
\begin{abstract}
The GNVW index of a one-dimensional reversible quantum cellular automaton
is determined by crossed local doubled-state marginals. We ask how many
individual input references must be retained on each preparation when the
entire strict output window remains accessible. For a qubit chain of
forward and inverse microscopic radius at most $R$, a fixed reference
aperture needs all $2R$ sites: any proper subset admits an exact equality
between different-index physical records. Allowing references to be chosen
afresh changes the resource: $R$ references per copy suffice, and we
construct a single pair of infinite compatible automata of indices $2,1$
whose entire-output records agree for every reference subset of size
less than the largest odd integer $b\le R$. Thus the movable-aperture
threshold is exactly $R$ for odd $R$, and lies in $\{R-1,R\}$ for even $R$.
The construction uses a nested Clifford completion involving exterior
gauge partners and obeys the strict microscopic causal radius in both
directions. An even-block spin-flip obstruction prevents full masking of
one embedded matrix factor by that method, but does not settle the
remaining even-radius case. The exact aliases survive common flagged
reference erasure and arbitrarily many preparations. We distinguish
identifiability from finite-shot cost and from stability under an
ambient local-action norm.
\end{abstract}

\section{Physical experiment and index convention}
The one-dimensional QCA index is classical structure theory for
local reversible automorphisms \cite{gnvw}. Local overlap and doubled-state
formulas \cite{gnvw,rww} make it experimentally meaningful in settings
with system-reference correlations \cite{ddp}. We consider incompleteness
on the reference rail alone, not on the output rail. The problem is
whether changing retained reference addresses over different fresh
copies can identify the index even if no one preparation retains the
entire window.

For comparison, the earlier two-rail aperture result \cite{lin2026sparse}\ (Theorem 1) limits both input-reference and output sites per copy, using a common block Clifford and opposite partial shifts to give an order-$R$ lower bound. It does not settle a reference-only aperture when the entire output window is available, nor the exact odd-radius threshold and fixed-address obstruction established here. The proof below does not rely on that earlier bound.

Fix one physical qubit per site of the two-sided chain and positive
integer $R$. Candidate automorphisms $\alpha$ and $\alpha^{-1}$ each have
microscopic range at most $R$. We use the Heisenberg pullback $\alpha$,
and write $g_\alpha$ for the multiplicative index in the forward
transport orientation (a forward right shift has index $2$).
On a long periodic ring the map must agree near the observed window
with an infinite-chain automorphism. We do not assign an anomalous
index to a finite-dimensional inner automorphism.
Elementary reversible routing is allowed. If dynamics are restricted
to a bounded number of local disjoint gate layers alone, their index is
one and the discrimination question is vacuous.

Let $I=[0,2R-1]$, $L=[0,R-1]$, $H=[R,2R-1]$. Prepare a unit Bell pair
between each physical input $j\in I$ and a reference $J_j$, with the
exterior physical inputs independently maximally mixed.
Apply the QCA only to the physical chain; retain all outputs $O_I$
and only a chosen set $S\subset I$ of $k$ references. No reference
coding, missing-reference measurement or exterior output access
is allowed. The resulting normalized state satisfies
\begin{equation}\label{eq:choi}
 \operatorname{Tr}(\rho_S^\alpha A\otimes B)
 =\tau(\alpha(A) B^{\mathsf T}),
\end{equation}
where $\tau$ is normalized product trace, $A$ acts on all observed
outputs and $B$ on references in $S$. This is the unit Bell contraction,
with the exterior trace included. In the tensor Pauli basis, a signed
image whose support is not contained in $S$ has zero pairing with
every reference test on that menu.

Let each selected reference independently survive with calibrated
probability $s_j>0$, with a state-independent classical flag revealing
the survivor set. Before noise the state is $\rho_S^\alpha$, after
noise it is the direct sum of $\rho_F^\alpha$ over $F\subset S$ with
probability $w_F=\prod_{j\in F}s_j\prod_{j\in S\setminus F}(1-s_j)$,
including the fixed erasure symbols. Equality persists under this and
any common postprocessing. The all-survival sector has positive
probability; the upper identification statements also hold for
correlated flags if that joint survival probability is positive for
each required menu. No assumption that individual survival alone
implies joint survival is made.

Block $R$ sites into cells of dimension $d=2^R$.
GNVW's adjacent-cell overlap identity (Proposition 13 in \cite{gnvw})
and normalized Choi contraction give, in our forward convention,
\begin{equation}\label{eq:indexpurity}
 g_\alpha^2=
 \frac{\operatorname{Tr}[(\rho_{O_HJ_L}^\alpha)^2]}
      {\operatorname{Tr}[(\rho_{O_LJ_H}^\alpha)^2]} .
\end{equation}
Indeed the squared overlap is the sum of squared normalized trace
pairings of orthonormal matrix bases; in the normalized doubled-state
description this is $d^2$ times the crossed purity, so dimension
factors cancel. The purities are positive. This formula presumes both
full crossed marginals, not just arbitrary lower-order reference
correlations.

\section{A fixed-position obstruction and a movable upper bound}
\begin{proposition}
For every predetermined proper reference subset of $I$ there exist
two compatible infinite QCAs of different index, each of range at
most $R$ in both directions, giving exactly the same all-output
record at that subset. Full retention determines the index.
\end{proposition}
\begin{proof}
Choose an omitted reference $j\in I$ and the lane $j+R\mathbb Z$.
The lane intersects $I$ twice, in two sites $a,u=a+R$. If $j=u$,
compare a forward shift by $R$ on the lane with adjacent disjoint
pairwise swaps on the lane chosen to swap $a,u$; if $j=a$ reverse the
shift, leaving the swaps unchanged. In the first case input $a$ reaches
output $u$ in both worlds, whereas the input to output $a$ is exterior
for the shift and $u$ for the swap. Since the reference $J_u$ is
discarded, this difference produces only independent maximally mixed
output at $a$. The other case is the reflected argument. All other
lanes are stationary, and the remaining observed Bell pairs are
identical. The index is $2$ or $1/2$ for the shift and $1$ for swaps;
the maps periodize on sufficiently long rings of length a multiple
of $2R$. The support radius is exactly $R$.
At full retention equation~\eqref{eq:indexpurity} gives uniqueness.
\end{proof}

For a movable aperture with $k=R$, acquire the two crossed marginals
in equation~\eqref{eq:indexpurity} on separate fresh copies by the
menus $L,H$. Full output access includes both crossed output parts.
Known positive joint survival suffices to recover each marginal in
principle. Thus $k_{\rm id}(R)\le R$, where $k_{\rm id}(R)$ denotes the
least movable aperture for exact identification over the allowed QCA
class. The fixed-position counterexample above depends on the omitted
position; it does not prove any lower bound against movable choices.

\section{The common all-menu alias}
\begin{theorem}\label{th:main}
For each odd $1\le b\le R$ there exists one pair of compatible
infinite qubit QCAs of forward indices $2$ and $1$, with actual
microscopic range at most $R$ in both directions, satisfying
\[
  \rho_S^A=\rho_S^B\qquad \text{for every } S\subset I,\quad |S|<b .
\]
In particular
\[
 k_{\rm id}(R)=R\quad(R\text{ odd}),\qquad
 R-1\le k_{\rm id}(R)\le R\quad(R\text{ even}).
\]
This is a simultaneous exact obstruction even with every output of
$I$ observed.
\end{theorem}

\subsection{A physical code and exterior completion}
Use the notation
\[
 a=R-1,\quad u=2R-1,\quad C=[2R-b,u],\quad G=C\setminus\{u\},
 \quad \Lambda=a+R\mathbb Z.
\]
With period $P_0=8R$, gauge swaps couple each $j\in G$ to $j+R$,
and are repeated by all integer multiples of $P_0$. They are disjoint
and off the lane $\Lambda$. Other unlisted off-lane sites are stationary.
Candidate $A$ shifts the lane forward one step and makes the gauge swaps.
The base candidate $B_0$ swaps consecutive lane pairs
$a+2mR\leftrightarrow a+(2m+1)R$ and makes the same gauge swaps.
For both maps output $u$ sees input $a$; output $a$ sees exterior
input $-1$ in $A$ and $u$ in $B_0$.
Each interior gauge output $j$ sees exterior input $j+R$.

Replace the image algebra in $B_0$ with a finite Clifford on
$D=C\cup(G+R)$, whose action is specified as follows and repeated
every period. Write $X_E=\prod_{j\in E}X_j$, $Z_E=\prod Z_j$.
For each odd $\ell=3,5,\ldots,b$ let
$r=2R-\ell$, $s=r+1$, $f=r+R$, $e=s+R$, and set
\[
 P=X_{[s,u]},\quad Q=Z_{[s,u]},\quad U=X_rX_s,\quad V=Z_rZ_s.
\]
Candidate $B$ has positive Hermitian generator images:
\begin{equation}\label{eq:table}
\begin{array}{c|cc}
\text{output site}&\alpha_B(X)&\alpha_B(Z)\\\hline
a&X_C&Z_C\\
e&PX_e&QZ_e\\
f&PUX_e&QVZ_e\\
s&UX_e&VZ_e\\
r&X_f&Z_f
\end{array}
\end{equation}
The four rows below $a$ occur for every suffix group; all other
images are those of $B_0$.
The pairing on $C$ is odd, so its two logical generators
anticommute and commute with every other row.

We check the entire Pauli algebra assignment. Over the binary
symplectic field, $\lvert[s,u]\rvert=\ell-1$ is even, so $P,Q$
commute; $U,V$ commute because their overlap is two. The only
nonzero mutual brackets are $[P,V]=[Q,U]=1$, each at $s$.
For different nested suffix groups, the larger group's $U,V$
are to the left of the smaller group, while its $P,Q$ see a full
smaller suffix. The smaller single-axis strings have even weight
there. All inter-group brackets thus vanish. The completed rows
$e,f,s$ have the cross-bracket matrix of $P,PU,U$ against $Q,QV,V$,
which is off-diagonal ones. The shared exterior input $e$ supplies
one in every cross-bracket, hence the sum in $\mathbb F_2$ is the
identity. The $r$ row is the independent exterior input $f$.
All same-axis brackets vanish, and different groups have distinct
exterior inputs. There are $1+4(b-1)/2=2b-1$ canonical output pairs
on exactly $2b-1$ input qubits in $D$. Their invertible commutation
matrix proves that the full signed assignment is a matrix algebra
isomorphism implemented by a finite Clifford unitary (relative to
the base permutation). For $b=1$ only $a$ remains and its assignment
is the original base image $u$.

The signs of $Y=iXZ$ follow, not independently chosen:
\[
\begin{array}{c|c}
a&(-1)^{(b-1)/2}Y_C\\
e&(-1)^{(\ell-1)/2}Y_{[s,u]}Y_e\\
f&(-1)^{(\ell-1)/2}Y_rY_{[s+1,u]}Y_e\\
s&-Y_rY_sY_e\\
r&Y_f
\end{array}
\]
Products $PU$ and $QV$ reduce by same-axis cancellation on $s$.
All word signs are recovered in generator order using the phase rule
$(x,z,h)(x',z',h')=(x+x',z+z',h+h'+2z\cdot x'\pmod4)$
for the representation $i^h X(x)Z(z)$.
This construction involves no ancillary physical sites beyond the
actual chain: exterior partners are off-window sites of the same
physical system.

\subsection{Strict range and infinite index}
For row $a$, input supports run from $2R-b$ to $u$,
so the farthest input is at distance $R$.
For row $e$, they run from $s$ to $u$ with the exterior input $e$,
and for row $f$ from $r$ and $s+1$ through $u$ with exterior $e=f+1$.
Their largest distances are $e-s=f-r=R$.
Row $s$ uses only $r,s,e$ with $e-s=R$; row $r$ uses only
$f=r+R$. All other images are permutation images at distance
zero or $R$. This proves the strict microscopic forward radius,
not merely an estimate from circuit depth. For the inverse, an
input-site observable at $j$ commutes with the image under $\alpha$
of every output-site algebra at $i$ with $|i-j|>R$.
Applying the inverse, the inverse image commutes with all such
remote output algebras. The commutant in the quasi-local tensor
algebra is supported in $[j-R,j+R]$. Equivalently the inverse
binary Pauli coefficients at each site are the symplectic brackets
with the corresponding forward images, which vanish outside that
interval. Thus both directions satisfy the same range.

The finite Clifford completion acts on disjoint translates of $D$,
each inside $[2R-b,3R-2]+nP_0$ of length at most $2R-1$.
Their product defines a genuine locally implemented infinite
automorphism. The lane shift, paired swaps and exterior gauge swaps
also exist first on the infinite chain. The whole rule periodizes
on any ring $N=M P_0$, $M\ge1$; the lane length is even
and the native causal neighborhood wraps only the expected exterior
site $-1$ to $N-1$. No truncation at a seam is used.
By GNVW multiplicativity and local implementation, the Clifford
and swaps have index one. The forward lane shift is a shift of the
dimension-two factor in each blocked $R$-cell, with stationary
spectators, so $g_A=2$ and $g_B=1$.

\subsection{Simultaneous equality for all allowed reference menus}
Expand any joint output observable on all of $I$ in tensor Paulis.
For a word $W$ there are precisely three cases.

If $W$ is nonidentity at some interior gauge site $r$ or $s$,
the exterior partner $f$ or $e$, respectively, always carries a
nonidentity single-site Pauli in both images. Under $B$ any
additional code factors in row $s$ cannot cancel that exterior
partner, since other interior rows never use its site.
Partners of different gauge outputs are distinct. Exterior outputs
$e,f$ are not observed and occur as identities. Thus pairing
with every reference test on $I$ vanishes in both worlds.

If all gauge outputs and output $a$ are identity, every remaining
interior image is the same signed permutation word in both
candidates, and no such input site lies in $C$.

Finally if all gauge outputs are identity and $a$ is nontrivial,
candidate $A$ has an exterior Pauli at $-1$ which is uncancellable
by other interior outputs. Candidate $B$ has one of the three
full-weight logical Paulis on $C$, with the stated sign.
Other interior images use no site in $C$; hence if $|S|<b$ any
reference test on $S$ misses a nonidentity factor. Both contractions
in~\eqref{eq:choi} are exactly zero.

These exhaustive cases prove equality of every signed coefficient
for the \emph{same} pair and simultaneously all menus $|S|<b$,
even when the output test is joint on all $2R$ outputs. Tensor
transpose signs are respected by \eqref{eq:choi}; for a visible
word with masks $(x,z,h)$ they multiply the Pauli coefficient by
$i^{h+|x\cap z|}\in\{\pm1\}$. The equality is not inferred from
an incomplete numerical enumeration. Under common flagged reference
noise every survival sector still has equal states, as do all
common measurements and adaptive choices of menus on independent
copies. The two hypotheses then have equal transcript laws and
optimal equal-prior error $1/2$ regardless of preparation count.

At $S=C$ the observable $X_{O_a}\otimes X_{J_C}$ is $0$ under
$A$ and $1$ under $B$, providing a full-order distinction.
Independently, the crossed marginal on $O_HJ_L$ in either candidate
has just four nonzero Pauli coefficients from the ordinary Bell
pair at $O_u,J_a$. For the other direction only the identity
survives in $A$; in $B$ the four encoded Pauli coefficients
survive. All other crossed nonidentity words vanish by the same
classification. With $d=2^R$ the two ordered purities are
\[
\begin{array}{c|cc}
&\operatorname{Tr}(\rho_{O_HJ_L})^2&
 \operatorname{Tr}(\rho_{O_LJ_H})^2\\\hline
A&4/d^2&1/d^2\\
B&4/d^2&4/d^2
\end{array}
\]
where the notation means $\operatorname{Tr}[\rho^2]$.
The ratio in~\eqref{eq:indexpurity} confirms the forward indices.
Choosing $b=R$ for odd $R$ and $b=R-1$ for even $R$ proves
Theorem~\ref{th:main}, using the movable upper bound from Section 2.

\section{A precise even-radius limitation and open aperture}
The even case cannot be closed by replacing the odd logical
pair by an arbitrary full-weight qubit embedding. On an even block
of $R$ qubits let
\[
 \Theta(T)=Y^{\otimes R}T^{\mathsf T}Y^{\otimes R}.
\]
This map is linear and reverses order:
$\Theta(T_1T_2)=\Theta(T_2)\Theta(T_1)$.
Each weight-$w$ tensor Pauli has eigenvalue $(-1)^w$.
Suppose an embedded matrix factor $M_2$ had all its traceless logical
operators supported only in the full-weight operator subspace.
Then its logical $X,Z$, and their product $XZ$ (a scalar multiple
of the traceless $Y$), would be fixed by $\Theta$ for even $R$.
But $\Theta(XZ)=ZX=-XZ$, a contradiction. This obstruction
extends beyond Clifford embeddings, but concerns one fully masked
matrix factor, not arbitrary pairs of QCA records. Two distinct-index
records could share lower-weight components or use exterior-induced
compressed channels which are not homomorphisms. The case $k=R-1$
at even radius is unresolved.

\section{Exact checks and scope}
The accompanying independent signed verifier checks canonical
generator commutation, the inverse Pauli map and microscopic support
on compatible periodic rings (84 configurations), not merely
an unsigned Pauli representation. On all odd $b\le R\le5$ it compares
the signed low-reference-weight Choi coefficients of every Pauli
word on the entire output window, with no output sparsity constraint.
The number of output words with differing full-reference coefficients
is $3\cdot4^{2R-b}$, and common nonzero coefficients below weight $b$
number $\sum_{j=0}^{\min(b-1,2R-b)}\binom{2R-b}{j}3^j$;
these counts check the analytic classification. All signs and counts
are exact integers. Finite enumeration does not substitute for the
all-radius analytical proof.

A fixed-position omission and a movable aperture are genuinely two
different measurement contracts. Our main result holds for a known
strict physical radius, inaccessible discarded references and exterior
outputs, and independently repeatable copies. It does not treat
reference encoding before erasure, coherent multiplexing of choices
on the same copy, one-site translation-invariance promises, arbitrary
noisy evolution or finite-time preparation of a routing. The
positive flagged-survival upper is an identifiability statement, not
an optimal sample complexity. The weak lower bounds at finite radius
do not furnish a radius-uniform noise efficiency guarantee.
No real-device or anomalous index of an isolated finite ring is
claimed.

\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}